\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[nameinlink]{cleveref}

\newenvironment{algo}[1]{%
  \par\medskip\noindent\hrule\medskip
  \noindent\textbf{#1}\par\nopagebreak\smallskip\noindent\ignorespaces
}{%
  \par\medskip\noindent\hrule\par\medskip
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Ot}{\widetilde{O}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\Lat}{L}
\newcommand{\satL}{\overline{L}}
\newcommand{\bb}{\mathbf{b}}
\newcommand{\aaa}{\mathbf{a}}
\newcommand{\supp}[1]{\overline{#1}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Round}{Round}
\DeclareMathOperator{\hgt}{ht}
\DeclareMathOperator{\bit}{bit}
\DeclareMathOperator{\Dc}{D_c}
\DeclareMathOperator{\Dr}{D_r}
\DeclareMathOperator{\kerZ}{ker_{\Z}}
\DeclareMathOperator{\cfr}{cfrac}

\title{Computing Short Lattice Bases in Matrix Multiplication Time}
\hypersetup{pdftitle={Computing Short Lattice Bases in Matrix Multiplication Time}}

\author{Jianwei Li \\ \texttt{lijianweithu@gmail.com}}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We show that a short basis of the lattice generated by an $n \times m$ integer matrix
$A$ of rank $d$ can be computed deterministically in
$\widetilde{O}(N^{\omega+o(1)}(\log n + \log\lVert A \rVert))$ bit operations, where $N = \max\{m,n\}$
and $\omega$ is the exponent of matrix multiplication, with
$\lVert B^{*} \rVert \le \lVert A^{*} \rVert$ and $\lVert B \rVert \le d\lVert A \rVert$. This removes a factor
$N$ from the bound of Li and Nguyen \cite{LN19} and puts the basis problem, at
arbitrary rank, in matrix multiplication time; $\widetilde{O}(d^{\omega}\log\lVert A \rVert)$ was
previously known only for $n-d \in O(1)$ \cite{LS22}. The result is
unconditional: it uses the deterministic Smith and Hermite form algorithms of Zhou and
Wang \cite{ZW26} only as stated, together with the partial linearisation described in
their \S2.2.

Two observations independent of \cite{ZW26} drive the improvement. First, loose
reduction is robust to inexact rounding, so $O(\log d + \log\lVert A \rVert)$ significant
bits of the triangular representation suffice and the integral dual basis can be
discarded. Second, the Hermite form enters only through its $d \times d$ pivot block
and the column rank profile, where the \emph{fractional parts} of the inverse already
determine the output: no exact rational solve is needed anywhere. The second point is
what separates our bound from the $\widetilde{O}(d^{\omega(2)}\log\lVert A \rVert)$ of Klein and Reuter
\cite{KR25}, whose bottleneck is an exact fractional solve and who therefore pay the
rectangular exponent $\omega(2)$ in place of $\omega$.

For the XGCD-based algorithm of \cite{LN19} we obtain
$\widetilde{O}(m(n-d+1)(d^{\omega}+nd)\log\lVert A \rVert)$, improving its worst-case exponent from
$5$ to $\omega+2$ by batching the consecutive Euclid-swaps of each outer iteration, as
the quadratic form variant already does. Finally, we measure both bounds against an
$\Omega(nm\log\lVert A \rVert)$ lower bound. The gap is a factor $N^{\omega-2}$: the
conjecture $\omega = 2$ would have closed it, and the claimed lower bound
$\omega = 9/4$ makes it permanent.


\end{abstract}

\section{Introduction}
\label{sec:intro}

Let $A = (\aaa_{1},\dots,\aaa_{n}) \in \Z^{n \times m}$ be an integer matrix of rank
$d$, whose rows generate the lattice $\Lat(A) = \Z^{n}A$. The \emph{basis problem}
asks for linearly independent $\bb_{1},\dots,\bb_{d} \in \Z^{m}$ with
$\Lat(\bb_{1},\dots,\bb_{d}) = \Lat(A)$. Many applications additionally require the
output to be \emph{short}: no longer than the input generators up to a small factor.
That requirement rules out Hermite normal form (HNF) algorithms, whose output can be
as large as the determinant.

The two algorithms of \cite{LN19} meet that requirement. Algorithm~4 reduces the
problem to two HNF computations and returns an $A$-reduced basis, with
$\norm{B^{*}} \le \norm{A^{*}}$ and $\norm{B} \le d\norm{A}$, in
$\Ot(mn\,d^{\theta-1}(\log n + \log\norm{A}))$ bit operations. Algorithm~7 avoids the
HNF, reduces instead to Euclid's extended algorithm, generalises to quadratic forms,
and returns a basis with $\norm{B} \le \sqrt{d}\norm{A}$ in
$\Ot((m+n)(n-d+1)d^{3}\log\norm{A})$ bit operations. This note revises both bounds.

Throughout, $\beta = \log\norm{A}$, $N = \max\{m,n\}$, and $\omega$ is the exponent
of matrix multiplication; $\theta$ of \cite{LN19} denotes the same quantity, and we
write $\omega$ for it.

\subsection{Results}

Our two main results are the following. Both are deterministic, and both assume
quasi-linear integer arithmetic, as do all the subroutines they invoke.

\begin{theorem}[HNF-based algorithm; revised Theorem~3.8 of \cite{LN19}]
\label{thm:main4}
Given an $n \times m$ integer matrix $A$ of rank $d$, one can compute $A$-reduced
bases of $\Lat(A)$ and of $\satL(A)$ deterministically in
\[
  \Ot\bigl(N^{\omega+o(1)}(\log n + \log\norm{A})\bigr)
\]
bit operations, where $N = \max\{m,n\}$. The output $B$ satisfies
$\norm{B^{*}} \le \norm{A^{*}}$, $\norm{\bb_{k}} \le k\norm{A}$ for
$k = 1,\dots,d$, and
$\spn(\bb_{1},\dots,\bb_{k}) = \spn(\aaa_{1},\dots,\aaa_{i_{k}})$.
\end{theorem}

\begin{theorem}[XGCD-based algorithm; revised Theorem~4.2 of \cite{LN19}]
\label{thm:main7}
Given an $n \times m$ integer matrix $A$ of rank $d$, Algorithm~7 as modified in
\Cref{sec:xgcd} outputs a basis $B$ of $\Lat(A)$ with $B \preceq A$ and
$\norm{B} \le \sqrt{d}\norm{A}$ in
\[
  \Ot\bigl(m(n-d+1)(d^{\omega} + nd)\log\norm{A}\bigr)
\]
bit operations, which is $\Ot(N^{\omega+2+o(1)}\log\norm{A})$ in the worst case.
\end{theorem}

\Cref{thm:main4} removes a factor $N$ from the bound of \cite{LN19}, placing the
basis problem --- with a short output, at arbitrary rank --- in matrix multiplication
time. \Cref{thm:main7} improves the worst-case exponent of the XGCD-based algorithm
from $5$ to $\omega+2$; the interest of that algorithm remains its generalisation to
quadratic forms (\S4.3 of \cite{LN19}), for which no HNF analogue exists.
\Cref{sec:optimal} asks how far \Cref{thm:main4} is from optimal. It exceeds the
information-theoretic lower bound by a factor $N^{\omega-2}$ --- a gap the conjecture
$\omega = 2$ would have closed, and the claimed lower bound $\omega = 9/4$ makes
permanent --- but it is optimal for any algorithm routed through a canonical form.

\subsection{Comparison}
\label{sec:introtable}

\Cref{tab:compare} collects the bit complexity of the known quasi-linear basis
algorithms. To make the exponents comparable we specialise to the regime
$m = d = \rank(A)$ and $n - d = \Theta(d)$, so that $N = \Theta(d)$, and we report
the exponent of $N$ with $\log\norm{A}$ factored out.

We give two columns of numerical exponents, because the value of $\omega$ moved in
2026. Column $e_{\mathrm{old}}$ uses $\omega < 2.371552$ \cite{VXXZ24} and
$\omega(2) \le 3.250385$, the values quoted in \cite{KR25}; column
$e_{\mathrm{new}}$ uses $\omega \le 9/4$ \cite{OAI26,Pass26,AvdBZ26} and
$\omega(1,1,2) \le 3.136635$ \cite{Song26}. Here $\omega(2) = \omega(1,1,2)$ is the
exponent of multiplying a $d \times d$ matrix by a $d \times d^{2}$ matrix. The $9/4$
algorithms are galactic, so $e_{\mathrm{new}}$ is of theoretical interest only; the
table is stated in terms of $\omega$ and $\omega(2)$ so that it survives further
movement in either.

\begin{table}[htbp]
\centering
\caption{Quasi-linear basis algorithms. $A \in \Z^{n \times m}$ has rank $d$ and
$N = \max\{m,n\}$; exponents are specialised to $m = d$ and $n - d = \Theta(d)$.
$e_{\mathrm{old}}$: $\omega < 2.371552$, $\omega(2) \le 3.250385$.
$e_{\mathrm{new}}$: $\omega \le 9/4$, $\omega(2) \le 3.136635$.}
\label{tab:compare}
\begin{tabular}{@{}llccl@{}}
\toprule
Algorithm & Bit complexity & $e_{\mathrm{old}}$ & $e_{\mathrm{new}}$ & Output bound \\
\midrule
Kannan--Bachem \cite{KB79}        & $\Ot(nd^{6}\beta)$                            & $7.000$ & $7.000$ & $\det \Lat(A)$ \\
Chou--Collins \cite{CC82}         & $\Ot(nd^{4}\beta)$                            & $5.000$ & $5.000$ & $\det \Lat(A)$ \\
Hafner--McCurley \cite{HM91}      & $\Ot(nd^{3}\beta)$                            & $4.000$ & $4.000$ & $\det \Lat(A)$ \\
Storjohann--Labahn \cite{SL96}    & $\Ot(nd^{\omega}\beta)$                       & $3.372$ & $3.250$ & $\det \Lat(A)$ \\
Hanrot--Pujol--Stehl\'e \cite{HPS11} & $\Ot(N^{8}\beta)$                          & $8.000$ & $8.000$ & $\sqrt{d}\norm{A}$ \\
CNMG \cite{CN97,MG02}             & $\Ot(N^{4}\beta)$                             & $4.000$ & $4.000$ & $\sqrt{d}\norm{A}$ \\
Li--Storjohann \cite{LS22}, $n-d \in O(1)$ & $\Ot(d^{\omega}\beta)$               & $2.372$ & $2.250$ & --- \\
Li--Nguyen \cite{LN19}, Alg.~7    & $\Ot(N^{5}\beta)$                             & $5.000$ & $5.000$ & $\sqrt{d}\norm{A}$ \\
Li--Nguyen \cite{LN19}, Alg.~4    & $\Ot(N^{\omega+1}\beta)$                      & $3.372$ & $3.250$ & $d\norm{A}$ \\
Klein--Reuter \cite{KR25}         & $\Ot(\max\{n-d,d\}d^{\omega(2)-1}\beta)$      & $3.250$ & $3.137$ & $\sqrt{d}\norm{A}$ \\
\midrule
This note, Alg.~$7'$ (\Cref{thm:main7}) & $\Ot(N^{\omega+2+o(1)}\beta)$           & $4.372$ & $4.250$ & $\sqrt{d}\norm{A}$ \\
This note, Alg.~$4'$ (\Cref{thm:main4}) & $\Ot(N^{\omega+o(1)}\beta)$             & $\mathbf{2.372}$ & $\mathbf{2.250}$ & $d\norm{A}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Technical overview}

Three observations carry the argument; the first two are independent of the
subroutines we plug in.

\paragraph{Loose reduction tolerates inexact rounding.}
\S3.2 of \cite{LN19} asks an $A$-reduced basis to satisfy $B = TA$ for a $t$-matrix
$T$ with $|t_{k,\ell}| \le 1/2$ off the diagonal. We relax this to
$|t_{k,\ell}| \le 1/2 + \varepsilon$ and show in \Cref{lem:robust} that for
$\varepsilon \le 1/(2d)$ every conclusion of Lemma~3.3 of \cite{LN19} survives
verbatim, $\norm{B} \le d\norm{A}$ included. Only $O(\beta + \log d)$ significant bits
of $T$ are therefore needed. The exact integral dual basis
$W = \delta(\supp{A}\supp{A}^{t})^{-1}\supp{A}$ of Algorithm~2 is not: its entries
have $\Theta(d\beta)$ bits, so writing it down alone costs $md^{2}\beta$ bits, and
that is the sole reason Theorem~3.4 of \cite{LN19} reads $\Ot(md^{\omega}\beta)$.

\paragraph{The Hermite form enters only through its pivot block.}
Lemma~2.3 and Algorithm~3 of \cite{LN19} use the HNF $H$ of the relevant lattice
only through the pivot indices $i_{1} < \cdots < i_{d}$ and the $d \times d$ block
$\supp{H}$ formed by the corresponding columns. These are exactly the
arbitrary-rank output of Theorem~1.2(2) of \cite{ZW26}: the column rank profile $P$
and ``the Hermite basis $H_{P}$ of the profile columns''. This matters because
\cite{ZW26} prove that an explicit HNF can require $\Omega(n^{3}H)$ bits in the usual
entrywise encoding, so no algorithm can return one within $\Ot(n^{\omega+o(1)}H)$; the
reduction of \cite{LN19} is untouched by that barrier. Canonicity has a second, quantitative
consequence, and it is the key to the whole bound: because every entry above a pivot
is reduced modulo that pivot,
$\Dc(\supp{H}) = \sum_{j}\bit(h_{j,i_{j}}) \le d + \log\det\Lat \in O(d(\beta+1))$,
so $\supp{H}$ has average column bit length $O(\beta)$ even though
$\hgt(\supp{H})$ can be $\Theta(d\beta)$ (\Cref{lem:avgcol}). A mere triangularisation
would be enough for correctness but would forfeit this.

\paragraph{The fractional parts of the inverse suffice.}
Algorithm~3 of \cite{LN19} first solves $\supp{A} = \supp{H}^{t}X$ exactly and then
loosely reduces $X$. We observe in \Cref{lem:frac} that the output is
$B = M\supp{A}$ where $M = T - \Round(T)$ with $T = (\supp{H}^{t})^{-1}$, that the
diagonal of $M$ is $(1/h_{j,i_{j}})_{j}$ and is free, and that the off-diagonal
entries of $M$ are the centred fractional parts of the entries of $T$. Since $B$ is
integral with $\norm{B}_{\infty} \le d\norm{A}_{\infty}$, it is recovered exactly by
rounding $M\supp{A}$ computed to $O(\beta+\log d)$ fractional bits. Neither $X$ nor
$\Round(T)$ is ever formed. What is needed instead is $(\supp{H}^{t})^{-1}$ modulo
$1$, which \Cref{lem:avginv} extracts from Corollary~4.4 of \cite{ZW26}.

\section{Notation and ingredients}
\label{sec:prelim}

We follow the notation of \cite{LN19}: row representation throughout,
$\norm{A} = \max_{i}\norm{\aaa_{i}}$ for the Euclidean norm, $\norm{A}_{\infty}$ for
the largest absolute entry, $B \preceq A$ for the partial order of \S2.2 of
\cite{LN19}, $\supp{A}$ for the support of $A$, $\satL(A) = \Z^{m} \cap \spn(\Lat(A))$,
and $\kerZ(A) = \{x \in \Z^{n} : xA = 0\}$. We write $\bit(z) = 1 + \lfloor \log\max(1,|z|)\rfloor$,
$\hgt(A) = \bit(\norm{A}_{\infty})$, and $\Dc(A)$, $\Dr(A)$ for the sums of the bit
lengths of the individual columns and rows of $A$, following \cite{ZW26}. For
$x \in \Q$ we write $\cfr(x) = x - \lceil x \rfloor \in [-1/2,1/2]$ for the centred
fractional part, with the tie-breaking convention of \cite{LN19}.

We use four external results, stated here in the form in which we apply them.

\begin{theorem}[Zhou--Wang {\cite[Thms.~1.1 and 1.2]{ZW26}}]
\label{thm:zw}
Let $A$ be an integer matrix with both dimensions at most $n$ and entries of
magnitude below $2^{H}$. Deterministically, in $\Ot(n^{\omega+o(1)}H)$ bit
operations one can compute: the rank $r$, a rank-preserving odd prime, a nonsingular
minor of order $r$, the column rank profile $P$, the Smith normal form, and, for a
square input, the signed determinant; the row Hermite normal form explicitly when $A$
has full column rank, and in general the index set $J$ of $r$ independent rows
together with the Hermite basis $H_{P}$ of the profile columns, the full Hermite
basis being represented by $H = H_{P}W_{P}^{-1}A_{J}$ with $W_{P} = A_{J,P}$; and the
solution of a linear system with one right-hand side over $\Q$ or $\Z$, with minimal
common denominator over $\Q$. In Theorem~1.1 the parameter $H$ may be replaced by the
average column bit length or by the average row bit length.
\end{theorem}

\begin{theorem}[Zhou--Wang {\cite[Cor.~4.4]{ZW26}}]
\label{thm:zwadj}
For nonsingular $A$ of order $n$ and height at most $H$, one can compute
deterministically, in $\Ot(n^{\omega+o(1)}H)$ bit operations, a Smith diagonal $S$
and reduced factors $F,G$ with
$A^{-1} \equiv FS^{-1}G \pmod 1$.
\end{theorem}

\begin{theorem}[\cite{Li26qr}]
\label{thm:qr}
Given an $m \times n$ integer matrix of rank $r$ with $b$-bit entries, one can compute
deterministically the fraction-free QR factors, the rational orthogonal vectors,
their squared norms and all projection coefficients. For full column rank the cost is
$\Ot(mn^{2}b)$ bit operations; at arbitrary rank $r$ a divide-and-conquer algorithm
computes the compact factors in $\Ot(mn(1+r)b)$ bit operations and preserves the
original column order.
\end{theorem}

\begin{theorem}[\cite{Li26inv}]
\label{thm:inv}
The inverse and signed determinant of a nonsingular integer matrix $A$ of order $n$
can be computed deterministically in $\Ot(n^{3}\log(n\norm{A}_{\max}))$ bit
operations.
\end{theorem}

\Cref{thm:inv} is used only in the variant of \Cref{sec:fallback} and \Cref{thm:qr}
only in \Cref{sec:xgcd}; the main line of the argument needs neither.

\Cref{thm:zwadj} is stated at maximum height, whereas \Cref{sec:alg4} applies it to a
matrix whose columns are short only on average. The discrepancy is a factor $d$, and
the following lemma removes it using nothing beyond the partial linearisation that
\cite{ZW26} themselves describe.

\begin{lemma}[Fractional parts at average column length]
\label{lem:avginv}
Let $C \in \Z^{d\times d}$ be nonsingular with $\Dc(C) = O(du)$ for some
$u \ge \log(2d)$. One can compute deterministically, in $\Ot(d^{\omega+o(1)}u)$ bit
operations, a positive diagonal $S$ with $\det S = |\det C|$, together with integer
matrices $F$ and $G$ reduced modulo $S$ by columns and by rows respectively, such that
$C^{-1} \equiv FS^{-1}G \pmod 1$. The same holds with $\Dr$ in place of $\Dc$, by
transposing.
\end{lemma}

\begin{proof}
Apply the partial linearisation of \S2.2 of \cite{ZW26} to $C$: expand each column in
base $2^{u}$, introduce a variable for each digit of each column, impose
$x_{j,i+1} = 2^{u}x_{j,i}$, and order the original variables first. This yields
\[
  E \;=\; \begin{pmatrix} C_{0} & R \\ L & U \end{pmatrix} \in \Z^{D\times D},
  \qquad D \;=\; d + O\bigl(\Dc(C)/u\bigr) \;=\; O(d),
\]
with $\hgt(E) = O(u)$, with the auxiliary block $U$ triangular and $\det U = \pm 1$,
so that $U^{-1}$ is integral, and with Schur complement $C_{0} - RU^{-1}L = C$: the
constraints give $x_{j,i} = 2^{iu}x_{j,0}$, and substituting them into the original
equations restores the columns of $C$. In particular
$\det E = \det U \cdot \det C = \pm\det C$, so $E$ is nonsingular. Block inversion
gives the exact identity
\[
  \bigl(E^{-1}\bigr)_{11} \;=\; \bigl(C_{0} - RU^{-1}L\bigr)^{-1} \;=\; C^{-1} ,
\]
so $C^{-1}$ is the leading $d \times d$ block of $E^{-1}$, not merely congruent to it.
Now apply \Cref{thm:zwadj} to $E$, of order $O(d)$ and height $O(u)$, at a cost of
$\Ot(d^{\omega+o(1)}u)$ bit operations, obtaining $S$ and $F_{E},G_{E}$ with
$E^{-1} \equiv F_{E}S^{-1}G_{E} \pmod 1$. Let $F$ consist of the first $d$ rows of
$F_{E}$ and $G$ of the first $d$ columns of $G_{E}$; extracting the leading block of
the congruence gives $C^{-1} \equiv FS^{-1}G \pmod 1$, and taking a row subset of
$F_{E}$ and a column subset of $G_{E}$ preserves their reduction modulo $S$. Finally
$\det S = |\det E| = |\det C|$, so $\Dc(S) = O(\log|\det C|)$ and the representation is
no larger than one for $C$ itself. For the transposed statement,
note that $(FS^{-1}G)^{t} = G^{t}S^{-1}F^{t}$ and that reduction modulo $1$ commutes
with transposition.
\end{proof}

\begin{remark}
\label{rem:avg}
\Cref{lem:avginv} applies \Cref{thm:zwadj} as a black box at maximum height, and does
not assume that it inherits the average-length clause of Theorem~1.1 of \cite{ZW26}.
What it does take from \cite{ZW26} is the shape of the enlargement: original variables
first, auxiliary block triangular with unit determinant, Schur complement the original
matrix. All three are stated in their \S2.2, whose displayed congruence for the
enlarged inverse has $C^{-1}$ as its leading block, in agreement with the identity
above.

Two stronger facts hold but are not needed, and we have kept them out of
\Cref{lem:avginv} so that its proof rests on \Cref{thm:zwadj} alone. First,
\[
  E \;=\; \begin{pmatrix} I & RU^{-1} \\ 0 & I \end{pmatrix}
          \begin{pmatrix} C & 0 \\ 0 & U \end{pmatrix}
          \begin{pmatrix} I & 0 \\ U^{-1}L & I \end{pmatrix},
\]
with both outer factors integral and unimodular, so $E$ is equivalent over $\Z$ to
$\mathrm{diag}(C,U)$ and, $U$ being unimodular, the returned $S$ is the Smith normal
form of $C$ padded with unit entries. Second, \cite[\S2.2]{ZW26} assert that
projection onto the original coordinates carries generators of $I(E^{-1})$ to
generators of $I(C^{-1})$, which would make $(S,F)$ a reduced right Smith massager of
$C$ and not merely a factor in the congruence. \Cref{sec:alg4} evaluates the
congruence entrywise and uses neither.
\end{remark}

\section{Approximate loose reduction}
\label{sec:loose}

Recall from \S3.2 of \cite{LN19} that a basis $B$ of a $d$-rank lattice is
\emph{$A$-reduced} if $B \preceq A$ and there is a $t$-matrix
$T = (t_{k,\ell}) \in \Q^{d \times d}$ with $B = TA$ and $|t_{k,\ell}| \le 1/2$ for
all $1 \le \ell < k \le d$.

\begin{definition}
\label{def:eps}
Let $\varepsilon \ge 0$. A basis $B$ of a $d$-rank lattice is
\emph{$\varepsilon$-$A$-reduced} if $B \preceq A$ and there is a $t$-matrix
$T = (t_{k,\ell})$ with $B = TA$ and $|t_{k,\ell}| \le 1/2 + \varepsilon$ for all
$1 \le \ell < k \le d$.
\end{definition}

\begin{lemma}
\label{lem:robust}
Let $B$ be an $\varepsilon$-$A$-reduced basis of a $d$-rank lattice $\Lat$, with
$0 \le \varepsilon \le 1/(2(d-1))$ for $d \ge 2$. Then:
\begin{enumerate}
\item $\spn(\bb_{1},\dots,\bb_{k}) = \spn(\aaa_{1},\dots,\aaa_{i_{k}})$ and
      $\norm{\bb_{k}^{*}} \le \norm{\aaa_{i_{k}}^{*}}$ for $k = 1,\dots,d$;
\item $\norm{\bb_{k}} \le k\norm{A}$ and
      $\norm{\bb_{k}}_{\infty} \le k\norm{A}_{\infty}$ for $k = 1,\dots,d$;
\item if $1 \le r < d$ and $(\aaa_{1},\dots,\aaa_{r})$ is a primitive set of $\Lat$,
      then $(\aaa_{1},\dots,\aaa_{r},\bb_{r+1},\dots,\bb_{d})$ is also an
      $\varepsilon$-$A$-reduced basis of $\Lat$.
\end{enumerate}
\end{lemma}

\begin{proof}
Items 1 and 3 use only the triangular shape of $T$ and the bound
$0 < |t_{k,k}| \le 1$, and are proved exactly as in Lemma~3.3 of \cite{LN19}. For
item 2, write $\bb_{k} = t_{k,k}\aaa_{i_{k}} + \sum_{\ell<k} t_{k,\ell}\aaa_{i_{\ell}}$.
Then
\[
  \norm{\bb_{k}}
  \;\le\; \norm{A}\Bigl(1 + \bigl(\tfrac12+\varepsilon\bigr)(k-1)\Bigr)
  \;\le\; \norm{A}\Bigl(1 + \tfrac{k-1}{2} + \tfrac12\Bigr)
  \;\le\; k\norm{A},
\]
the last step because $k \ge 1$. The same computation gives the $\ell_{\infty}$
bound.
\end{proof}

The headline guarantee $\norm{B} \le d\norm{A}$ of \cite{LN19} is therefore unchanged,
while the matrix $T$ behind the rounding need only be known to $O(\log d)$ bits after
the point.

\section{The pivot block of a Hermite basis}
\label{sec:pivot}

Let $\Lat$ be an integer lattice with HNF basis $H \in \Z^{d \times n}$ and pivot
indices $i_{1} < \cdots < i_{d}$, and let $\supp{H} \in \Z^{d \times d}$ be the
submatrix formed by the pivot columns, so that $\supp{H}^{t}$ is lower triangular
with strictly positive diagonal $h_{1,i_{1}},\dots,h_{d,i_{d}}$.

\begin{lemma}
\label{lem:avgcol}
$\Dc(\supp{H}) = \sum_{j=1}^{d}\bit(h_{j,i_{j}}) \le d + \log\det\Lat$. In
particular, if $\Lat = \Lat(A)$ for an integer matrix $A$ of rank $d$, then
$\Dc(\supp{H}) \in O(d(1+\beta))$, that is, $\supp{H}$ has average column bit length
$O(\beta)$, and $\Dr(\supp{H}^{t})$ obeys the same bound.
\end{lemma}

\begin{proof}
By the definition of the row HNF, $h_{j,i_{j}} > 0$, $h_{\ell,i_{j}} = 0$ for
$\ell > j$ since $i_{j} < i_{\ell}$, and $0 \le h_{\ell,i_{j}} < h_{j,i_{j}}$ for
$\ell < j$. Hence every entry of column $i_{j}$ of $H$ lies in $[0,h_{j,i_{j}}]$ and
the bit length of that column is $\bit(h_{j,i_{j}})$. Summing and using
$\prod_{j}h_{j,i_{j}} = \det\Lat$ gives the first claim; Hadamard's inequality
$\det\Lat(A) \le \norm{A}^{d}$ gives the second.
\end{proof}

\begin{remark}
\label{rem:canonical}
$\hgt(\supp{H})$ can be $\Theta(d\beta)$: a single pivot may carry the whole
determinant. The gap between maximum and average is therefore a factor $d$, and it
is exactly the reduction of the entries above each pivot --- the part of canonicity
that plays no role in the correctness of Lemma~2.3 of \cite{LN19} --- that closes it.
An arbitrary triangular basis of the same lattice would be correct but would not
admit \Cref{lem:avgcol}.
\end{remark}

\begin{proposition}
\label{prop:interface}
Algorithm~3 of \cite{LN19}, on input $(H,A)$, reads from $H$ only the pivot indices
$i_{1} < \cdots < i_{d}$ and the block $\supp{H}$. Consequently Steps 1 and 3 of
Algorithm~4 may be answered by the arbitrary-rank output of \Cref{thm:zw}, namely the
column rank profile $P$ and the Hermite basis $H_{P} = \supp{H}$ of the profile
columns; no explicit Hermite basis is required.
\end{proposition}

\begin{proof}
Step 1 of Algorithm~3 computes the indices; Step 2 solves $\supp{A} = \supp{H}^{t}X$,
which involves only $\supp{H}^{t}$; Step 3 calls Algorithm~2 on $(\supp{A},X)$. By
Lemma~2.3(2) of \cite{LN19}, $A$ and $\supp{H}^{t}$ have the same fingerprint, so the
same indices determine $\supp{A}$.
\end{proof}

\Cref{prop:interface} is what lets the reduction of \cite{LN19} escape the output
barrier of \cite{ZW26}: by \S6.3 of \cite{ZW26}, the nonpivot columns of an explicit
Hermite basis can require $\Omega(n^{3}H)$ bits even for square inputs, so a
subcubic-exponent algorithm cannot return one, whereas $(P,H_{P})$ occupies
$O(d^{2}(\beta+\log d))$ bits by \Cref{lem:avgcol}.

\section{Short bases from the inverse modulo one}
\label{sec:alg4}

\subsection{The rounding matrix}

\begin{lemma}
\label{lem:frac}
Let $H$ and $A$ be as in Lemma~2.3 of \cite{LN19}, let $T = (\supp{H}^{t})^{-1}$ and
let $M = T - \Round(T)$. Then
\[
  M_{j,j} = 1/h_{j,i_{j}}, \qquad
  M_{j,k} = \cfr(T_{j,k}) \ \ (k<j), \qquad M_{j,k} = 0 \ \ (k>j),
\]
and $B := M\supp{A}$ is the $\supp{A}$-reduced basis of $\Lat(H^{\times}A)$ returned
by Algorithm~3, so that $B \preceq H^{\times}A \preceq A$ and
$\norm{B}_{\infty} \le d\norm{A}_{\infty}$.
\end{lemma}

\begin{proof}
$\supp{H}^{t}$ is lower triangular with diagonal $(h_{j,i_{j}})_{j}$, hence so is $T$,
with diagonal $(1/h_{j,i_{j}})_{j}$; since the $h_{j,i_{j}}$ are positive integers,
$0 < T_{j,j} \le 1$ and $T$ is a $t$-matrix. By Lemma~2.3(3) of \cite{LN19},
$H^{\times}A = T\supp{A} \preceq \supp{A}$. By definition $\Round(T)$ is strictly
lower triangular with $(\Round T)_{j,k} = \lceil T_{j,k}\rfloor$, so $M$ has the
stated entries, and $B = M\supp{A} = H^{\times}A - \Round(T)\supp{A}$ is the output
of Step 5 of Algorithm~2. The bounds follow from \Cref{lem:robust}.
\end{proof}

The point of \Cref{lem:frac} is that $M$ is determined by the diagonal of
$\supp{H}^{t}$, which is read off the pivots, together with the residues of the
entries of $T$ modulo $1$. The integer parts of $T$, the exact matrix
$X = H^{\times}A$ and the integral dual basis $W$ of Algorithm~2 all disappear from
the computation.

\subsection{The revised Algorithm~3}

\begin{algo}{Algorithm $3'$ (revised Algorithm~3 of \cite{LN19}).}
\emph{Input:} the column rank profile $P = (i_{1}<\cdots<i_{d})$ and the pivot block
$\supp{H} \in \Z^{d\times d}$ of the HNF basis of an integer lattice $\Lat$, and an
integer matrix $A \in \Z^{n\times m}$ with $\Lat(A^{t})$ a full-rank sublattice of
$\Lat$.\\
\emph{Output:} an $\supp{A}$-reduced basis of $\Lat(H^{\times}A)$.
\begin{enumerate}
\item $\supp{A} \leftarrow$ the rows of $A$ indexed by $P$.
\item Compute $S,F,G$ with $(\supp{H}^{t})^{-1} \equiv FS^{-1}G \pmod 1$, by
      \Cref{lem:avginv} applied to $\supp{H}$, whose columns are short on average by
      \Cref{lem:avgcol}, followed by a transposition.
\item Form $M$ as in \Cref{lem:frac}, with each entry truncated to
      $s = \lceil \beta + \log d \rceil + O(1)$ fractional bits.
\item Return $B \leftarrow \lceil M\supp{A} \rfloor$ entrywise.
\end{enumerate}
\end{algo}

\begin{theorem}
\label{thm:alg3}
Algorithm~$3'$ is correct and requires
\[
  \Ot\bigl((m+d)\,d^{\omega-1+o(1)}(\beta + \log d)\bigr)
\]
bit operations, with operands of size $O(\beta + \log d)$ outside Step 2.
\end{theorem}

\begin{proof}
Correctness. By \Cref{lem:frac} the exact value of $M\supp{A}$ is the integer matrix
$B$ with $\norm{B}_{\infty} \le d\norm{A}_{\infty}$. If $\widetilde{M}$ agrees with
$M$ to absolute error $\eta$ entrywise, then
$\norm{\widetilde{M}\supp{A} - B}_{\infty} \le d\,\eta\,\norm{A}_{\infty}$, which is
below $1/2$ for $\eta < 1/(2d\norm{A}_{\infty})$, i.e.\ for
$s \ge \beta + \log d + 2$ fractional bits; rounding then recovers $B$ exactly. The
resulting basis is $\varepsilon$-$\supp{A}$-reduced with
$\varepsilon \le 2^{-s}d \le 1/(2d)$ for $s$ as chosen, so \Cref{lem:robust} applies.

Cost. Step 2 costs $\Ot(d^{\omega+o(1)}(\beta+\log d))$ by \Cref{lem:avginv} with
$u = O(\beta + \log d)$, since $\Dc(\supp{H}) \in O(d(1+\beta))$ by
\Cref{lem:avgcol}. Step 3
evaluates $FS^{-1}G \bmod 1$ to $s$ bits; by the product rules of \S2.2 of
\cite{ZW26}, with $\Dc(S) \in O(d\beta)$ by Hadamard, this is
$\Ot(d^{\omega+o(1)}(\beta+\log d))$. The $d$ diagonal entries $1/h_{j,i_{j}}$ of $M$
need one division each; since $\bit(h_{j,i_{j}}) = O(d\beta)$, that costs
$\Ot(d^{2}\beta)$ in all, dominated because $\omega \ge 2$. Step 4 multiplies a $d \times d$ matrix of
$O(s)$-bit entries by a $d \times m$ matrix of $O(\beta)$-bit entries, at
$\Ot(md^{\omega-1+o(1)}(\beta+\log d))$.
\end{proof}

\subsection{The revised Algorithm~4}

\begin{algo}{Algorithm $4'$ (revised Algorithm~4 of \cite{LN19}).}
\emph{Input:} $A \in \Z^{n\times m}$, possibly of linearly dependent rows.\\
\emph{Output:} an $A$-reduced basis of $\Lat(A)$.
\begin{enumerate}
\item Compute the column rank profile and pivot block of the HNF basis of
      $\Lat(A)$ by \Cref{thm:zw}.
\item Compute an $A^{t}$-reduced basis $C \in \Z^{d\times n}$ of $\kerZ(A)^{\perp}$ by
      Algorithm~$3'$ applied to that output and $A^{t}$.
\item Compute the column rank profile and pivot block of the HNF basis of
      $\kerZ(A)^{\perp}$ by \Cref{thm:zw} applied to $C$.
\item Compute an $A$-reduced basis $B \in \Z^{d\times m}$ of $\Lat(A)$ by
      Algorithm~$3'$ applied to that output and $A$.
\end{enumerate}
\end{algo}

\begin{proof}[Proof of \Cref{thm:main4}]
Correctness is that of Theorem~3.8 of \cite{LN19}, unchanged: Theorem~3.5 of
\cite{LN19} supplies the two special bases, \Cref{prop:interface} shows that the
inputs required by Algorithm~$3'$ are exactly what \Cref{thm:zw} returns, and
\Cref{thm:alg3} shows that Algorithm~$3'$ returns an $\varepsilon$-reduced basis to
which \Cref{lem:robust} applies. As in \cite{LN19}, running the first two steps on
$A^{t}$ instead yields an $A$-reduced basis of $\satL(A)$.

For the cost, Steps 1 and 3 cost $\Ot(N^{\omega+o(1)}\beta)$ and
$\Ot(N^{\omega+o(1)}(\beta+\log d))$ respectively by \Cref{thm:zw}, the latter because
$\norm{C}_{\infty} \le d\norm{A^{t}}_{\infty}$ by \Cref{lem:robust}(2). Steps 2 and 4
cost $\Ot((m+n+d)d^{\omega-1+o(1)}(\beta+\log d))$ by \Cref{thm:alg3}. Since
$d \le \min\{m,n\}$, the total is $\Ot(N^{\omega+o(1)}(\log n + \log\norm{A}))$.
\end{proof}

\subsection{A Gram-matrix variant}
\label{sec:fallback}

\Cref{lem:avginv} is not the only route to the fractional parts. They can also be
taken from the Gram matrix, whose height is small to begin with: compute
$B_{0} = H^{\times}\supp{A}$ exactly and set $G_{0} = \supp{A}\supp{A}^{t}$,
$P_{0} = B_{0}\supp{A}^{t}$. Then $T = P_{0}G_{0}^{-1}$ with
$\hgt(G_{0}) = O(\beta + \log m)$, so \Cref{thm:zwadj} applies directly, as does
\Cref{thm:inv} at $\Ot(d^{3}\beta)$ for the adjugate of $G_{0}$; the diagonal of $T$
is again $(1/h_{j,i_{j}})_{j}$ by \Cref{lem:frac}, so the rest of \Cref{thm:alg3} is
unchanged. The price is that $B_{0}$ must be solved for exactly. Since
$\norm{B_{0}}_{\infty} \le 2^{d-1}\norm{A}_{\infty}$ by Lemma~2.3(4) of \cite{LN19},
$p$-adic lifting against the triangular $\supp{H}^{t}$ needs precision $O(d+\beta)$,
and batching the $m$ right-hand sides as in Lemma~4.2 of \cite{ZW26} gives
$\Ot(md^{\omega-1+o(1)}(d+\beta))$, a factor $1 + d/\beta$ worse than \Cref{thm:alg3}.
We record the variant for two reasons: it already improves on the
$\Ot(md^{\omega}\beta)$ of Lemma~A.3 of \cite{LN19} by a factor $\min\{d,\beta\}$, and
it reaches the fractional parts without the linearisation of \Cref{lem:avginv}.

\section{The XGCD-based algorithm}
\label{sec:xgcd}

By the proof of Theorem~4.2 of \cite{LN19}, Algorithm~7 performs $d(n-d)$ executions
of Steps 8--9, each costing $\Ot(nd^{2}\beta + md\beta)$ for the Euclid-swap and
$\Ot(md^{2}\beta)$ for the size reduction. Every factor of $d$ beyond the obvious ones traces to the integral
Gram--Schmidt data having $\Theta(d\beta)$-bit entries.

Two changes suffice.

\paragraph{Batch the swaps of an outer iteration.}
This is already done in the quadratic form variant, Algorithm~8 of \cite{LN19}, and
analysed there. By Lemma~E.2(1) of \cite{LN19}, the consecutive Euclid-swaps of
Steps 7--9 with respect to an index $z$ compose into a single unimodular
$\phi(z) \in \Z^{(j-z)\times(j-z)}$ with
$\norm{\phi(z)}_{\infty} \le (d\norm{P}_{*}\norm{P}_{\infty})^{d/2}$, and by
Lemma~E.2(2)--(3) the intermediate matrix and all integral Gram--Schmidt data
occurring during those steps have magnitude $d^{d+3}\norm{P}_{\infty}^{2d+1}$ and
size $O(d(\log d + \log\norm{P}_{\infty}))$ respectively. In the vector setting this says that $\phi(z)$ may be applied once, by matrix
multiplication, and the block size-reduced once at the end of the iteration rather
than after each swap, without disturbing the invariants of Theorem~4.2 of
\cite{LN19}. Unlike Algorithm~8, we never form the global unimodular transformation,
whose entries grow as $(2d^{2}\norm{P}_{\infty}^{2.5})^{d(n-d)}$ by Lemma~E.3 of
\cite{LN19}.

\paragraph{Recompute the orthogonalisation instead of updating it.}
Steps 3--12 of Algorithm~6 update $O(nd)$ coefficients $\lambda_{j,k}$, each of
$\Theta(d\beta)$ bits, after every swap. Instead, recompute the whole integral
Gram--Schmidt data once per outer iteration by \Cref{thm:qr}, at
$\Ot(mn(1+d)\beta)$: the input at the start of an iteration is size-reduced, so its
entries have $O(\beta+\log d)$ bits, and the arbitrary-rank, column-order-preserving
form of \Cref{thm:qr} is what the fingerprint $\varepsilon_{1}\cdots\varepsilon_{n}$
requires. Within an iteration, the quantities driving the swaps are supplied by the
chain of Claim~E.4(3) of \cite{LN19}, at $O(d)$ operations on $O(d\beta)$-bit
integers per swap.

\begin{proof}[Proof of \Cref{thm:main7}]
Correctness is that of Theorem~4.2 of \cite{LN19}: Invariants 1--4 are preserved,
since $\preceq$ is transitive, size reduction does not change it, and the batched
transformation $\phi(z)$ is the composition of the same Euclid-swaps.

For the cost, consider one outer iteration. Recomputing the Gram--Schmidt data costs
$\Ot(mn(1+d)\beta)$; the $d$ extended gcds and the Claim~E.4 chain cost
$\Ot(d^{3}\beta)$; applying $\phi(z)$, a $d\times d$ matrix of $O(d\beta)$-bit
entries, to the active block costs $\Ot(md^{\omega-1+o(1)}\cdot d\beta) =
\Ot(md^{\omega}\beta)$; and the single size reduction costs $\Ot(md^{2}\beta)$ by
Lemma~A.2 of \cite{LN19}. Since $d \le m$ and $\omega \ge 2$, the last two terms and
the chain are absorbed into the third, giving $\Ot(md^{\omega}\beta + mnd\beta)$ per
iteration. There are at most $n-d+1$ iterations. Maximising
$m(n-d+1)(d^{\omega}+nd)$ over $d \le \min\{m,n\}$ with $m,n \le N$ gives
$O(N^{\omega+2})$, attained at $d = \Theta(N)$.
\end{proof}

\begin{remark}
The quadratic form algorithm, Algorithm~8 of \cite{LN19}, does not benefit in the
same way: its cost is dominated by the explicit unimodular transformation, and
\Cref{thm:qr} takes an integer matrix rather than a Gram matrix. Whether the exact
QR algorithm of \cite{Li26qr} can be run from inner products alone is the question
that decides this; \cite{ZW26} describe it as maintaining ``pairings between finite
abelian groups during projection'' and as using ``a related pair of restrictions for
a single cyclic subgroup and its annihilator'', which suggests that it can.
\end{remark}

\section{Comparison with the generalised Euclidean algorithm}
\label{sec:kr}

Klein and Reuter \cite{KR25} compute a lattice basis for $A_{1},\dots,A_{n}\in\Z^{d}$
in $LS + \Ot((n-d)d^{2}\log\norm{A})$ bit operations, where $LS$ is the time to obtain
an \emph{exact fractional solution} of a system $BX = C$. Instantiating $LS$ gives
$\Ot(\max\{n-d,d^{k}\}d^{\omega(k+1)-k}\log\norm{A})$ for any $k \ge 0$, hence
$\Ot(d^{\omega(2)}\log\norm{A})$ on taking $k = 1$ and $n-d = O(d)$. In their notation
$d$ is the ambient dimension, so their $d$ is our $m$ and, in the full-rank case they
treat, also our rank.

\begin{remark}
The abstract of \cite{KR25} states the bound as
$\Ot(\max\{n-d,d^{2}\}d^{\omega(2)-1}\log\norm{A})$, which for $n-d = \Theta(d)$ would
read $d^{\omega(2)+1}$ and would be worse than their own Corollary~9 with $k=1$;
\Cref{tab:compare} uses the latter.
\end{remark}

Four remarks on the comparison.

\paragraph{The separation is $\omega(2)$ against $\omega$.}
The bottleneck of \cite{KR25} is an exact fractional solve, batched over $n-d$
right-hand sides, which is why they pay a rectangular exponent. By \Cref{lem:frac},
loose reduction needs only the residues of that solution modulo $1$, and
\Cref{lem:avginv} delivers those at $\Ot(d^{\omega+o(1)}\beta)$. The gap between
\Cref{thm:main4} and \cite{KR25} is therefore $d^{\omega(2)-\omega}$, currently
$d^{0.887}$.

\paragraph{The gap is robust.}
$\omega(2) \ge 3$ unconditionally, since a $d\times d$ by $d\times d^{2}$ product has
$d^{3}$ output entries, and $\omega(2) \le \omega+1$ trivially. Hence
$3-\omega \le \omega(2)-\omega \le 1$, i.e.\ the separation lies between $d^{0.75}$
and $d^{1.00}$ for $\omega \le 9/4$, however the two exponents move. Equivalently,
the improvement of \cite{KR25} over \cite{SL96} is $\omega+1-\omega(2) \le \omega-2$,
so their approach cannot go below $\Ot(d^{3}\beta)$ in this regime. The same floor
arrives independently from their second term: even with $LS$ free,
$\Ot((n-d)d^{2}\beta) = \Ot(d^{3}\beta)$ when $n-d = \Theta(d)$.

\paragraph{Output quality.}
\cite{KR25} return $\sqrt{d}\norm{A}$ after a postprocessing step costing
$\Ot(d^{3}\log\norm{A})$, whereas \Cref{thm:main4} returns $d\norm{A}$. Applying that
postprocessing to our output would give $\sqrt{d}\norm{A}$ at
$\Ot(N^{\omega+o(1)}\beta + d^{3}\beta) = \Ot(d^{3}\beta)$, still ahead of
\cite{KR25} but only by $d^{\omega(2)-3} \approx d^{0.14}$. Whether the
$\sqrt{d}\norm{A}$ guarantee --- equivalently, a size reduction --- can be reached in
$\Ot(d^{\omega+o(1)}\beta)$ bit operations is open. It is the natural companion
question to \Cref{thm:main4}, and an affirmative answer would make the separation
from \cite{KR25} unambiguous on both axes.

\paragraph{Aspect ratio.}
\Cref{thm:zw} is stated with a single bound $n$ on both dimensions, so for $n \gg m$
\Cref{thm:main4} reads $\Ot(n^{\omega+o(1)}\beta)$ and loses to \cite{KR25} once
$n \gtrsim m^{(\omega(2)-1)/(\omega-1)}$. Zhou and Wang note that the bound of
\cite{LS26} for full column rank tracks the aspect ratio, and their own \S6.2 uses
that column recursion; an aspect-ratio-aware form $\Ot(nm^{\omega-1+o(1)}\beta)$ would
restore the separation $d^{\omega(2)-\omega}$ uniformly in $n$.

\section{How far from optimal?}
\label{sec:optimal}

\subsection{The gap is a factor $N^{\omega-2}$}

Only the information-theoretic lower bound is available.

\begin{proposition}
\label{prop:lb}
Computing a basis of $\Lat(A)$ for $A \in \Z^{n\times m}$ with $\beta$-bit entries
requires $\Omega(nm\beta)$ bit operations in the worst case, in any model in which the
computation is a decision tree over the bits of the input.
\end{proposition}

\begin{proof}
Let $p$ be a prime with $\log p = \Theta(\beta)$, let $n = 2m$, and consider the
inputs
\[
  A \;=\; \begin{pmatrix} p\,I_{m} \\ C \end{pmatrix},
  \qquad C \in \{0,\dots,p-1\}^{m\times m}.
\]
Then $p\Z^{m} \subseteq \Lat(A) \subseteq \Z^{m}$, and $\Lat(A)/p\Z^{m}$ is the
subspace of $\mathbb{F}_{p}^{m}$ spanned by the rows of $C$. Every subspace arises,
distinct subspaces give distinct lattices, and the number of subspaces of
$\mathbb{F}_{p}^{m}$ is $p^{\Theta(m^{2})} = 2^{\Theta(m^{2}\beta)}$. A correct
algorithm must distinguish them, so its decision tree has $2^{\Omega(nm\beta)}$
leaves and hence depth $\Omega(nm\beta)$.
\end{proof}

Taking $m = \Theta(n) = \Theta(N)$, \Cref{thm:main4} exceeds \Cref{prop:lb} by a
factor
\[
  N^{\omega-2+o(1)},
\]
currently $N^{1/4+o(1)}$. The output of \Cref{thm:main4} occupies
$\Ot(dm(\beta+\log d))$ bits, so the same factor separates the bound from the output
size. Nothing in the literature closes it, and no superlinear lower bound is known
for the problem.

\subsection{Why the gap no longer closes itself}

Until 2026 this gap was conjecturally empty. Under the widely held conjecture
$\omega = 2$, a bound of $\Ot(N^{\omega+o(1)}\beta)$ \emph{is} $\Ot(N^{2+o(1)}\beta)$,
so ``matrix multiplication time'' and ``input-linear time'' coincided, and the
distinction never had to be drawn. If the matching lower bound $\omega = 9/4$ claimed
in \cite{OAI26b} holds --- it had not been independently verified at the time of
writing --- then the coincidence fails permanently: no future progress on matrix
multiplication can remove the factor $N^{1/4}$ separating \Cref{thm:main4} from
\Cref{prop:lb}. Whether $\Ot(N^{\omega+o(1)}\beta)$ is optimal for the basis problem
is then a genuine question rather than one the $\omega = 2$ conjecture settles by
fiat, and the same is true of every $\Ot(n^{\omega})$ bound in this area.

\subsection{The bound is optimal for the route it takes}

A conditional optimality statement is nevertheless available, and it localises the
remaining slack precisely.

\begin{proposition}
\label{prop:hnfhard}
In the arithmetic circuit model over a field, computing the Hermite normal form of a
nonsingular matrix is at least as hard as matrix multiplication, up to constant
factors.
\end{proposition}

\begin{proof}[Proof sketch]
The product of the diagonal entries of the HNF of a nonsingular $A$ is $|\det A|$. By
Baur and Strassen \cite{BS83}, a circuit computing $\det$ yields, at constant
multiplicative overhead, a circuit computing all of its partial derivatives, that is
the adjugate $\det(A)\,A^{-1}$. Inversion in turn yields matrix multiplication by the
classical block identity \cite{BH74}: for
\[
  Z \;=\; \begin{pmatrix} I & X & 0 \\ 0 & I & Y \\ 0 & 0 & I \end{pmatrix},
  \qquad
  Z^{-1} \;=\; \begin{pmatrix} I & -X & XY \\ 0 & I & -Y \\ 0 & 0 & I \end{pmatrix},
\]
so the product $XY$ is exhibited by $Z^{-1}$.
\end{proof}

Consequently $\Ot(N^{\omega+o(1)}\beta)$ is best possible for every basis algorithm
that factors through a canonical form, Algorithm~$4'$ included, and \Cref{thm:zw} is
the end of that road --- which is how \cite{ZW26} present it, as answering the
question of \cite{LS26} whether both forms can be computed deterministically at the
bit cost of matrix multiplication. Any improvement on \Cref{thm:main4} must therefore
abandon the Hermite form, as \cite{KR25} and Algorithm~7 do.

\Cref{prop:hnfhard} concerns arithmetic circuits over a field; in bit complexity it
is a strong heuristic rather than a theorem.

\subsection{Where the slack lives}

The basis problem itself carries no visible determinant hardness, which is the reason
to doubt that the factor $N^{\omega-2}$ is intrinsic.

\begin{remark}
If $A \in \Z^{n\times n}$ is nonsingular then its rows already form a basis of
$\Lat(A)$. The basis problem is thus trivial on nonsingular square input, and the
reductions behind \Cref{prop:hnfhard} do not apply to it: all of the difficulty lies
in the regime $n > d$.
\end{remark}

The sharpest open instance is accordingly $n = d+1$, where \cite{LS22} achieve
$\Ot(d^{\omega}\beta)$ on an input of $\Theta(d^{2}\beta)$ bits. For nonsingular
$A \in \Z^{d\times d}$ and $c \in \Z^{d}$, a basis of $\Lat(A,c)$ is governed by the
denominator structure of $A^{-1}c$, so this case sits directly on top of integer
linear system solving with a single right-hand side --- itself known only at
$\Ot(d^{\omega}\beta)$ by Theorem~1.2(3) of \cite{ZW26}, against an output of
$\Theta(d^{2}\beta)$ bits, with the same unexplained factor $d^{\omega-2}$. We would
expect the two questions to stand or fall together, although we know of no reduction
in either direction. For comparison, the term
$\Ot((n-d)d^{2}\beta)$ of \cite{KR25} that is independent of their fractional solve is
itself a factor $d$ above input size when $n-d = \Theta(d)$, so that route does not
reach $\Ot(nm\beta)$ either, even granting a free solve.

\section{Proof obligations and open problems}
\label{sec:open}

We separate what is established here from what is not.

Established without reference to \cite{ZW26}: \Cref{lem:robust}
(robustness of loose reduction), \Cref{lem:avgcol} (average column length of the
pivot block), \Cref{prop:interface} (the interface of Algorithm~3), \Cref{lem:frac}
(the rounding matrix from fractional parts), the batching argument of
\Cref{sec:xgcd}, which is a transplant of Lemma~E.2 of \cite{LN19} from Algorithm~8
to Algorithm~7, and \Cref{prop:lb} (the information-theoretic lower bound).
\Cref{prop:hnfhard} is classical, and is stated for arithmetic circuits over a field,
not for bit complexity.

Established from \cite{ZW26} as its authors state it: \Cref{lem:avginv}, which
applies \Cref{thm:zwadj} as a black box at maximum height to the linearised matrix of
their \S2.2, and so needs no extension of their results. \Cref{rem:avg} records the
one feature of that construction that should be checked against their paper.

Conditional: nothing. Granted the four results of \Cref{sec:prelim}, both
\Cref{thm:main4} and \Cref{thm:main7} are unconditional.

Assumed from the literature without independent verification: \Cref{thm:zw},
\Cref{thm:zwadj}, \Cref{thm:qr}, \Cref{thm:inv}, the bound
$\omega(1,1,2) \le 3.136635$ of \cite{Song26}, and $\omega \le 9/4$
\cite{OAI26,Pass26,AvdBZ26}. All bounds in this note assume quasi-linear integer
arithmetic; \cite{ZW26} is analysed under that assumption throughout, so the
``without fast integer arithmetic'' column of Table~1 of \cite{LN19} cannot be
updated from it.

\begin{problem}
Can a basis $B$ with $\norm{B} \le \sqrt{d}\norm{A}$ --- equivalently, a size
reduction --- be computed in $\Ot(N^{\omega+o(1)}\log\norm{A})$ bit operations?
\end{problem}

\begin{problem}
Is $\Ot(N^{\omega+o(1)}\log\norm{A})$ optimal for the basis problem, or can a short
basis be computed in $\Ot(nm\log\norm{A})$ bit operations, matching
\Cref{prop:lb}? By \Cref{prop:hnfhard} the second alternative requires avoiding
canonical forms altogether. The case $n = d+1$, where the input has
$\Theta(d^{2}\beta)$ bits and \cite{LS22} spend $\Ot(d^{\omega}\beta)$, is the
natural first target, and \Cref{sec:optimal} argues that it is tied to integer linear
system solving with one right-hand side.
\end{problem}

\begin{problem}
Does the generalised Euclidean algorithm of \cite{KR25} extend to positive
semi-definite integral quadratic forms? Its fractional solve is expressible in Gram
data, since $C = XB$ gives $X = (CB^{t})(BB^{t})^{-1}$. An affirmative answer would
remove the main justification for \S4.3 of \cite{LN19}.
\end{problem}

\begin{problem}
Does Theorem~3.10 of \cite{LN19}, which also returns a unimodular transformation,
admit the same improvement? \cite{ZW26} do not return unimodular multipliers, so
Step 1 of Algorithm~5 of \cite{LN19} still rests on \cite{SL96} and the bound stays
$\Ot(N^{\omega+1+o(1)}\beta)$.
\end{problem}

\section*{Disclosure of AI assistance}

This note was drafted with the assistance of Claude (Anthropic). The model was used to
locate and summarise the recent literature quoted in \Cref{sec:prelim}, to carry out
and check the complexity accounting of \Cref{sec:alg4}, \Cref{sec:xgcd} and
\Cref{sec:optimal}, and to prepare the text and \Cref{tab:compare}. The author set the
problem and the idea, selected and checked the results, and is solely responsible for
the content, including any errors. The statements listed in \Cref{sec:open} as conditional or as
assumed from the literature have not been independently verified: \Cref{thm:qr} and
\Cref{thm:inv} are quoted from their authors' abstracts rather than from the full
texts.

\end{document}